\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.30in,height=9.10in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,microtype}
\usepackage{tikz,fancyhdr,xcolor}
\usepackage[bookmarksnumbered,colorlinks=true,linkcolor=blue!47!black,citecolor=green!34!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Splay Trees Are o(log log n)-Competitive},pdfauthor={Jiacheng Shi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\rot}{\mathrm{OPT}_{\mathrm{rot}}}
\newcommand{\alg}{\textnormal{\textsc{Splay}}}

\newcommand{\calF}{\mathcal F}

\newcommand{\calV}{\mathcal V}
\newcommand{\tw}{\mathsf T}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\repo}{https://github.com/shijc25/splay-subloglog}
\newcommand{\source}[3]{\href{\repo/blob/v1.0.0/Splay/#1.lean\#L#2}{\texttt{#3}}}
\allowdisplaybreaks[2]\emergencystretch=1.3em
\title{\bfseries Splay Trees Are $o(\log\log n)$-Competitive}
\author{Jiacheng Shi}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that ordinary bottom-up splaying serves any sequence of successful
searches on $n$ keys at cost
\[
 O\!\left(n-k+\opt(X)\frac{\log\log k}{\log\log\log k}\right),
\]
where $k$ is the number of distinct keys requested in $X$ and iterated
logarithms are truncated for small arguments. The starting tree is arbitrary.
The offline optimum can choose its own starting tree. In particular there
is no additive term if every key is requested.

We record the last time each key appeared on a search path. Equal times
are the main obstacle to counting by records. We show that in an interval
with no requests, a path meeting both endpoints limits the diversity of
time stamps seen on subsequent paths. We use this property twice in a
forbidden-alternation argument. Sampling the first visits shared by many
rows lets us describe a common time using several bits at once.
The proof in Lean covers path lengths, searches and rotations, and cursor
instructions for the same online execution.
\end{abstract}
\section{Introduction}

How much could a splay tree save if it knew the next search? What if it
knew all the searches in advance and could change the tree in any way
permitted to a binary search tree algorithm? Sleator and Tarjan~\cite{ST}
conjectured that the saving is at most a constant factor. The algorithm
they proposed does not even keep balance information. After a search it
moves the requested key to the root by a prescribed sequence of rotations.

The first general improvement over logarithmic competitiveness for
splaying was obtained by Chmel, Haeupler, Hlad\'ik, Kouck\'y, Roeyskoe,
Rozho\v{n}, Sladk\'y and Tarjan~\cite{Chmel}. Writing $L_i$ for the
$i$-fold logarithm of $n$, bounded below by one, their factor is
$O(L_2L_3^2)$, using an ordered pairing process. For an intermediate
refinement in Lean, see the discussion of \texttt{Results.splay\_refined}
in Poindexter~\cite[Section 1]{Poi}. Poindexter~\cite[Theorem 1]{Poi}
obtains $O((n+\opt_{\rm root})L_2L_3)$ for the sum of path lengths,
using the same pairing process. Here $\opt_{\rm root}$ pays one unit
per rotation and one per request served at the root. We give a factor
below $L_2$ for the same bottom-up splay algorithm.

Let $X$ be a word of length $m$ on an ordered set of $n$ keys and let $k$
be the size of its support. Put $\ell(0)=0$ and
$\ell(x)=\floor{\log_2 x}$ for positive integers $x$. Write
\[
 L(x)=1+\ell(\ell(x)),\qquad M(x)=1+\ell(L(x)),\qquad K=2^{154}.
\]
Let $\opt(X)$ denote the minimum total size of the root-connected parts
exposed in serving $X$, over all initial trees and all legal rearrangements.
Section~\ref{sec:model} specifies this convention. Write $z_+=\max(z,0)$.

\newpage
\begin{theorem}\label{thm:main}
Start $\alg$ in any binary search tree $T$ on the $n$ keys.
Let $N$ be the total number of vertices on its search paths, $C$ its
cost counting searches and rotations, and $P$ the length of the cursor
program of Section~\ref{sec:model}. For $L=L(k)$ and $M=M(k)$,
\begin{align*}
 M(N-31(n-k))_+ &\le K L\,\opt(X),\\
 M(C-62(n-k))_+ &\le K L\,\opt(X),\\
 2M(P-93(n-k))_+ &\le 3K L\,\opt(X).
\end{align*}
The program is online. All three inequalities hold for every prefix,
with the parameters of that prefix.
\end{theorem}

\begin{corollary}\label{cor:limit}
With an additive allowance of $62n$, $\alg$ is $o(\log\log n)$-competitive
in search and rotation cost, even against an offline algorithm with an
independently chosen initial tree.
\end{corollary}

The additive allowance is uniform in the little-$o$ assertion. Indeed,
$L(k)/M(k)\le 2L(n)/M(n)$, as follows by grouping values of $L$ between
consecutive powers of two. More explicitly, put $i=\ell(L(k))$ and
$j=\ell(L(n))$. Then $(1+j)/(1+i)\le 1+j-i\le 2^{j-i}$ and
$L(k)/L(n)\le 2^{i+1-j}$. Thus the competitive coefficient divided by
$L(n)$ is at most $2K/M(n)$. A single search in a long path shows why an
arbitrary prescribed initial tree requires some allowance when $k$ is small.

\paragraph{Context.}
Wilber~\cite{Wilber} introduced lower bounds against offline search trees.
Tango trees~\cite{Tango} achieve an $O(L_2)$ competitive ratio by maintaining
paths in a reference tree. For a different tree, Cha-cha,
\v{C}ech et al.~\cite{Cha} propose two levels of preferred paths.
Our question is about the fixed update rule of Sleator and Tarjan.
Levy and Tarjan~\cite{LT} characterize dynamic optimality of Splay
in terms of approximate monotonicity under taking subsequences.
Lu and Li~\cite{LL} give a lower bound of $13/4$ for path length
against a fixed tree. Constant competitiveness remains open.

A second line of work represents a search execution by points in
the key--time plane~\cite{geometry}. For Greedy, Guo et al.~\cite{GPSW}
obtained a sublogarithmic factor, and Lewenstein~\cite{Lew} proved a
double-logarithmic bound, also in terms of the number of distinct
requested keys. The first-visit method for Greedy~\cite{Shi} compares a
visit with the lifetime of an offline subtree. We use intervals
missed by the offline execution and the entire history of actual
splay paths. Many keys with equal last-visit times may lie on one
such path. We use no competitive guarantee for Greedy.

\paragraph{Outline.}
Scan away from a request, counting strict records of the last-visit
times. A potential bounds total path length by ten times the number of
records. For each record we find a time interval and a key interval
whose product avoids the offline execution. This groups records into
$O(\opt)$ rows. Each record also determines a first visit, which may
be shared by many rows.

Here is the counting problem that results. We can count a family of
records economically when each row and each first visit can agree on
a common date. To force agreement, we replace many first visits by a
single earlier sample. There are two counts. Within each row we first
bound the number of records using the same sample. We then keep one
representative of each such group. In the second count the sample key
can stand in for the representative's key. A row can describe the date
with $O(L/M)$ possible labels. A sample needs more labels, but there
are correspondingly fewer samples. A bound on pairs at a prescribed
distance in the first-visit lists pays for the first count. This is
where we can afford to group $\Theta(M)$ binary digits at a time.

\section{Executions and comparison rows}\label{sec:model}

The keys are $0,\ldots,n-1$. A valid tree has these keys in this
inorder, each occurring once. A search for a key at depth $d$ visits
$d+1$ vertices. Bottom-up splaying promotes this key until it reaches
the root. With one ancestor left, rotate once. With at least two,
if the first two edges on the way up have the same direction, first
promote the parent and then the key. Otherwise promote the key twice.
Thus the cost with rotations included is $1+2d$.

\paragraph{Three accounts of one execution.}
An exposure at the root either stops, leaving a hole containing the
whole tree, or takes the root and independently exposes the two
children. Record the keys and the holes in inorder, including empty
holes. A step may replace this tree by any valid tree admitting an
exposure with the same two lists. The requested key must be exposed,
and the charge is the number of exposed keys. This is the connected
model used to define $\opt$. One can expose exactly the search path
and rearrange it by the above rotations. The fringe subtrees in the
gaps are unchanged, so the total charge is $N$.

The rotation model permits a rotation at any edge at unit cost.
Serving a request costs its search path length and leaves the tree
unchanged. Each offline model permits a free choice of initial tree.
For their optima we have
\begin{equation}\label{eq:models}
 \opt(X)\le\rot(X),\qquad \rot(X)+m\le 2\opt(X).
\end{equation}
For the first inequality group rotations preceding a search with that
search. Trace its path backwards through the rotations. If the current
exposure reaches a rotated edge, include both ends, at an additional
cost of at most one key. A rotation wholly inside a hole can be
postponed to the first step reaching the hole, or dropped if there is
none. This postponement can be implemented by induction backwards on
the sequence of steps. Given an exposure for the next step, either
the rotation lies in a hole, in which case the same hole can be
changed on both sides of the step and the rotation passed to the
tail, or enlarging the exposure by the missing end makes the two
shapes agree outside the new exposure. When enlarging, open the
same hole also on the output side. Thus each rotation contributes at
most one to the total. For the converse, rotate the target up one edge at a time.
If its depth is $d$, this puts the $d$ former ancestors on two
spines, the right spine of its left subtree and the left spine of
its right subtree. Their combined length is at least $d$. Extend
the spines by rotating in one exposed vertex per rotation until
all $r-1$ other exposed vertices are on them. This uses at most
$r-1$ rotations in all. The resulting tree is prescribed by the
two inorder lists and the target. Serve the target at the root
and undo the analogous conversion of the output tree. The total
cost is at most $2r-1$.

The root-service convention of~\cite{Poi} restricts the instant of
service to a tree in which the requested key is the root. Each such
execution is legal in the rotation model with the same charge.
Conversely a search at depth $d$ can be replaced by $d$ promotions,
one service and $d$ inverse rotations. This places the conventions
within a constant factor.

A cursor can descend one edge, go up one edge, rotate at its
current subtree, or visit its current key. A rotation leaves the
cursor at the top of the rotated subtree. Descend to the target
and visit it. For a zig, go up and rotate. For a zig-zig go up
twice and rotate twice. For a zig-zag go up and rotate, twice.
Induction on the ancestor list verifies the resulting tree, with
the cursor back at the root. This counts $1+3d$ instructions. We
count the cursor instructions themselves. The comparisons and control
logic that generate the instructions are not separately charged.
Concatenation of request words concatenates the programs, with the
second program starting in the state left by the first. Hence
\[
 C=2N-m,\qquad 2P+m=3C.
\]

\paragraph{The only information we need from the optimum.}
Number the searches from $0$ to $m-1$. Write $q_t$ for the request,
$R_t$ for the keys on the actual splay path, and $W_t$ for a set of
reference keys. Put $G=\sum_t|W_t|$. Below, an interval means an
interval in the discrete order, and a touch is membership in a row.
We specify which history is used whenever both occur.

\begin{lemma}\label{lem:reference}
One can choose reference rows of total size $G\le2\opt(X)$ so that
$q_t\in W_t$, the first row contains all requested keys if $m>0$,
and in every key interval the consecutive nonempty restricted rows
have a common key.
\end{lemma}
\begin{proof}
Take the exposed keys of an optimum execution. In a nonempty interval
there is a unique highest key of the tree, the common ancestor of
the endpoints. As long as the interval is missed it lies in one hole
and the highest key stays the same. When it is hit, its highest key
before and after the step must be exposed. This proves the intersection
property. Add to the first row the union of all rows. This costs at most
the original total, and the first nonempty restricted row after day
zero meets the enlarged first row.
\end{proof}

We assume henceforth that $m>0$. The empty word has zero cost in
all the models. We fix the rows of Lemma~\ref{lem:reference}.
In particular $m\le G$ and $k\le G$.

\section{Records in the splay history}\label{sec:records}

At the beginning of day $t$ let $h_t(x)$ be the time stamp of $x$.
Initially this is the negative of its depth. After search $t$ give every
key in $R_t$ stamp $t+1$, retaining the old stamps elsewhere. The tree
is always heap ordered by nonincreasing stamp. Indeed, the search path
is rearranged above its untouched fringe subtrees and all path keys
receive the same new stamp.

Call the keys on the closed segment from $q_t$ to $x$, except for $x$
itself, the keys \emph{ahead of} $x$. A strict record beats the stamp of
every key ahead of it. A weak record allows ties. Write $Z_t$ for the
strict records. The query belongs to $Z_t$. Every path key is weak,
since the keys ahead of it are in its subtree. A key off the path is
blocked by the ancestor separating it from the query. Hence
\[
             Z_t\subseteq R_t\subseteq\{\text{weak records}\}.
\]
A maximal run of equal stamps on the path ends at a strict record.
In fact, unless its last key is the target, all keys ahead of this last
key lie below a child of strictly smaller stamp.

\begin{lemma}\label{lem:records}
If $Z=\sum_t|Z_t|$, then $C\le19 Z$ and $N\le10Z$.
\end{lemma}
\begin{proof}
Call a vertex internal if it has a child with the same stamp. Count
one unit for each internal vertex, and one for each two-edge path
downward that changes direction, uses a single stamp, and ends at an
internal vertex. Let $\Phi$ denote this count. It starts at zero.

Consider a search at depth $d$ with $g$ runs of equal stamps. Pair the
ancestor edges from the bottom, leaving at most one edge at the top.
Let $z$ count the pairs that change direction. Let $F$ denote the sum
of the potentials inside the untouched fringe trees. We claim
\[
 F+d+z\le\Phi+1+3(g-1),\qquad
 2\Phi'\le 2F+d+2z+7 ,
\]
where a prime denotes the state after the search. In a segment of
equal stamps every edge contributes its upper vertex. Each turning
pair wholly in the segment contributes another unit unless its lower
end is the last vertex of the segment. There are $g-1$ edges across
runs, at most $g-1$ pairs containing such an edge and at most $g$
exceptions at segment ends. This proves the first inequality.

In the new tree the path vertices form two spines below the target
with single vertices hanging off them. Follow the pairs in their
order of rotation. A same-direction pair prepends one spine vertex
and one hanging vertex on the same side. A turning pair prepends one
vertex on each side. The leftover edge adds at most one vertex.
A hanging vertex has no equal-stamp child. Thus there are at most
$1+\lceil d/2\rceil+z$ new internal vertices. A turn below the target
ends at a hanging vertex, so only the two turns starting at the
target can add to the second part of the potential. This gives the
second inequality. Subtracting yields
$1+2d+4\Phi'\le4\Phi+19g$. Sum and use $m\le Z$.
\end{proof}

It is important to refresh the entire path. For example, start with
root $0$ and right child $2$ with children $1,3$. Search for $1,0,3$
in order. On the second search both path keys have equal stamps.
Updating just the strict record $0$ would change the third set of
strict records from $\{1,2,3\}$ to $\{0,2,3\}$. All first visits
and all stamps below refer to the actual paths.

\section{What survives in an interval without requests}\label{sec:quiet}

Let $I$ be a key interval, and suppose $q_i\notin I$ for $s\le i<b$.
Put $k_i=|R_i\cap I|$. We allow the requests to alternate between
the two sides of $I$. In the related split problem~\cite{Split}
one removes each splayed key and continues on the two resulting
trees. Here the tree stays connected and a key outside $I$ can
be requested arbitrarily often.

\begin{lemma}\label{lem:quiet}
We have $\sum_{s\le i<b}(k_i-8)_+\le3|I|$. Suppose in addition that
$s<b$ and $R_s$ contains both endpoints of $I$. Write $v=k_s$.
\begin{enumerate}
\item At most $149+50\ell(v)$ days strictly after $s$ and before $b$
have $k_i\ge9$.
\item On each day $s<i<b$, whether long or short, the keys in
$R_i\cap I$ have at most $86+24\ell(v)$ different old stamps.
\item Take the union over $s<i<b$ of $Z_i\cap I$, including also all
of $R_i\cap I$ if $k_i\le8$. It contains at most
$36(150+50\ell(v))$ different keys.
\end{enumerate}
\end{lemma}

The second assertion concerns one later path. The third concerns the
union over arbitrarily many paths. In both cases the logarithm depends
on the number of keys visited on day $s$, even when $I$ is very long.

\begin{proof}
Call a subtree closed if all its keys are in $I$, with the empty
tree closed. Give a vertex in $I$ with nonclosed subtree weight three,
and every other vertex weight zero. Reduce a positive weight by one
if there is a downward chain of three vertices starting there, all in
$I$, with the unused child subtree closed at each vertex. A chain may
continue in either direction at each step. Let $E$ be the total weight.

\paragraph{One search.}
Put $k=k_i$ for this paragraph. Let $F$ be the total weight in
the fringe trees off the search path. Pair the ancestors from below
as in Lemma~\ref{lem:records}. Let $D$ count pairs whose two vertices
are in $I$ and whose two off-path subtrees are closed. Then
\begin{equation}\label{eq:energy}
 F+3k-2D\le E,\qquad E'+2D\le F+\min(3k,2k+8).
\end{equation}
For the first inequality every discount on the path forces the
next two path vertices, since the query is exterior. The triple
contains a paired edge and each pair accounts for at most two
discounts. For the second, assume the query is to the left. Consider
the $k$ vertices in increasing order, starting nearest the query.
They occur in this order on the way up. Each pair counted in $D$
leaves the larger vertex in a closed subtree off the new left-going
spine. This already saves three per pair.

For the other bound, the smaller vertex of a same-side pair goes
on the spine and the larger one hangs on its right. A mixed pair
places one vertex on each spine. Between the first and last vertices
in $I$ on the right of the query, there are no vertices on that side
outside $I$. Except at the two ends the right subtrees of the
resulting spine vertices are closed, since they lie between two
keys of $I$. Thus, apart from the end pairs, the retained vertices
form a consecutive chain with closed side trees. More explicitly,
a vertex of $I$ hanging off the spine has a closed subtree unless
it is in the outermost pair. A spine vertex has a closed side
subtree unless it is the outermost spine vertex of $I$. Give the
possible exceptional hanging vertex three units and the latter
spine vertex three, and allow one extra unit for each of the
last two positions of the remaining chain. All other spine
vertices cost at most two, and their number is at most $k-D$.
The same count applies with left and right interchanged.
This proves~\eqref{eq:energy}, hence $E'+(k-8)_+\le E$.
Initially $E\le3|I|$.

\paragraph{Keeping one chain.}
Among chains with closed side subtrees take one with greatest
weight $J$, and put $U=E-J$. We may require the chain to consist
entirely of keys in a specified set $A$. We will use both versions.
The preceding spine description gives a chain of newly stamped
keys with weight at least $E'-F-12$. Indeed, discard the two end
pairs at a cost of at most twelve. The remaining off-spine vertices
of $I$ are in closed trees.

If the old maximum can still be attained among unvisited keys,
$U'+[k\ge9]\le U$. Otherwise an old maximizing chain was met.
Its positive part is traversed in full, since the search cannot
enter a closed subtree. Thus $F\le U$ and $J\le3k$. Taking a new
chain on today's path gives
\begin{equation}\label{eq:fall}
 U'\le U+12,\qquad 3E'\le 2E+U+24 .
\end{equation}
For the latter inequality use $E'\le E-k+8$. In the unrestricted
version we can also use $U'+[k\ge9]\le U$ whenever $J'\ge J$.

On the first day the fringe contributes zero. A fringe subtree
meeting $I$ is confined there by the endpoints on the path. Hence
after day $s$ we have $U\le12$, $E\le3v$. Maintain
\[
 U\le A_0,\qquad E\le A_0+24+(3/2)^h,
 \qquad A_0=12,\quad h=2(\ell(v)+2)\quad\text{initially}.
\]
When~\eqref{eq:fall} is needed and $h>0$, increase $A_0$ by twelve
and decrease $h$ by one. The inequalities are preserved.
In the unrestricted version $U+A_0+25+25h$ pays one per long
day and never increases. At $h=0$ switch to $E$, which is at most
the remaining balance. This proves the first assertion.

For the stamp count, initially require membership in $A=R_s$.
After each search remove the visited vertices from $A$ if this
preserves the chain maximum. Otherwise replace $A$ by the whole
new path and use~\eqref{eq:fall}. All members of $A$ have a common
stamp. At most $U$ vertices in the next path inside $I$ lie
outside $A$, since each has positive weight off the chosen chain.
Now $A_0+12h+25$ is invariant and at $h=0$ bounds the entire
remaining energy. Thus at most $85+24\ell(v)$ vertices can be
exceptions to a common stamp.

\paragraph{The ends of an earlier path.}
For the last assertion take $x\in R_i\cap I$ and trace it back to
its last visit $j<i$. Such a $j\ge s$ exists. A key strictly between
the endpoints missed on day $s$ remains in a closed fringe tree.
If $x$ is strict, no key of $R_j\cap I$ lies ahead of it.
If $k_i\le8$, we claim that at most seventeen do.

Here is the separation argument. Bound a vertex's subtree by the
two nearest keys outside it, using sentinels at the ends. These
bounds stay fixed until the vertex is visited again. Any key $y$
of $R_j\cap I$ ahead of $x$ but missed on day $i$ has remained
unvisited since $j$, by weakness of $x$. Just after search $j$
the vertex $y$ cannot be on the spine facing $q_j$. Indeed, the
open subtree interval of a spine vertex extends to $q_j$ on
one side. The subtree interval of $x$ has not changed since
the end of day $j$. It contains $q_i$ and $x$, hence $y$, but
excludes $q_j$, which became the root on day $j$. The interval
of $y$ cannot be strictly inside that of $x$ while reaching
$q_j$ unless they share a boundary on that side. If they share
that boundary, $y$ lies below $x$ on the side toward $q_j$.
Since $q_j$ is exterior to $I$ and $y$ lies between $x$ and
$q_i$, the interval of $y$ then contains $q_i$. If $y$ is an
ancestor of $x$, it also contains $q_i$. Both cases contradict
the supposition that $y$ is missed. Thus $y$ was
hanging off the spine. Its subtree contained no other day-$j$
key, and each nonsentinel boundary was a day-$j$ spine key.
Between any two such missed vertices there must consequently be
a spine key, necessarily visited on day $i$. At most eight visited
keys and nine missed ones can lie ahead of $x$ in $R_j\cap I$.

Continue backwards if $j>s$ and $k_j\le8$. On reaching $s$ or a
long day, $x$ is among the first or last eighteen keys of the
restricted path. The first assertion now gives the desired bound.
\end{proof}

\section{Decomposing a path into intervals}\label{sec:panels}

For any key $x$ write $f_t(x)$ for the last day it was touched
before $t$, taking zero if there was no such day. For $x\in R_t$,
let $P_t(x)$ be the largest interval containing $x$ missed by all
$W_i$ for $f_t(x)\le i\le t$. Take $P_t(x)=\varnothing$ if this
is impossible. Call it the \emph{panel} at $(t,x)$. A row in our
count is a pair $(t,P_t(x))$. One search can give many rows.

\begin{lemma}\label{lem:panels}
There are at most $13G$ rows. At most $4G$ path occurrences have
empty panel. For each fixed day the path keys with a given nonempty
panel form a consecutive segment in key order.
\end{lemma}
\begin{proof}
For a vertex $x$ before the search let $(a,b)$ be its subtree
interval, delimited by the adjacent outside keys or the sentinels
$-1,n$. Call a path occurrence paid if the reference rows from
$f_t(x)$ through $t$ meet both $[a,x]$ and $[x,b]$. A single row
in this window then meets both. Indeed, in the sequence restricted
to $[a,b]$ one cannot pass from strictly left to strictly right
without meeting both sides in one row, by Lemma~\ref{lem:reference}.

Charge to such a day $i$. The same bounds $a,b$ occur at $x$
in the tree just before search $i$ or just after it. This is because
the subtree at an untouched vertex stays intact, and after a visit
we use the new tree. In a fixed tree the number of vertices whose
two sides are met by $W_i$ is at most $2|W_i|$. To see this, set
\[
             \mu(v)=|\{p\in W_i:p<v\}|+|\{p\in W_i:p\le v\}|.
\]
In $(a,b)$ induction gives at most $(\mu(b)-\mu(a)-1)_+$ such
vertices. When the root qualifies both increments at the root
are positive. A particular side of day $i$ at a particular key can
pay only once, since successive windows overlap only at the visit
itself, where they use opposite sides of the step. Thus there are
at most $4G$ paid occurrences. An empty panel entails payment.

Now let $x,y$ be adjacent path keys, $y$ nearer to the query,
possibly the query itself. Put $f=f_t(x)$ and $g=f_t(y)$. We
have $g\le f$, and every key ahead of $x$ has previous day at most
$g$. Indeed, $y$ is the first path vertex toward the query on
that side after $x$, and the intervening off-path vertices are
below $y$. If $y$ is unpaid, the segment between $x,y$ is missed
by the reference rows from $g$ through $t$. The query meets the
inward side of $y$'s subtree, and the outward boundary reaches at
least to $x$ by adjacency. Consequently $P_t(y)\subseteq P_t(x)$.

Suppose this containment is proper. There is a reference touch
in $P_t(x)$ on some day in $[g,f)$. In the interval between that
touch and $q_t$ take the last nonempty reference row before $f$
and the first one at or after $f$. They share a key $p$. Writing
$i,j$ for the two days, we have
\[
     g\le i<f\le j\le t,\qquad p\in W_i\cap W_j .
\]
As $W_j$ misses $P_t(x)$, the key $p$ is ahead of $x$. The day
$i$ is determined by $(j,p)$ as the preceding reference visit.
Every key ahead of $x$ has previous day at most $i$, while $x$
itself has previous day greater than $i$.

Fix $(j,p)$, the direction, and whether $j=t$. On a given day
the last observation determines $x$ uniquely. If the same data
were used on $t<t'$, then $j<t$. Neither the old query nor $x$
can be ahead of the second outer key $x'$, since they were touched
on $t$. Also $x'\ne x$ since $f_{t'}(x')\le j$. Both half-open
segments contain $p$, so $x'$ must be ahead of $x$ on day $t$.
But $i<f_{t'}(x')\le j<t$, a contradiction. This accounts for
at most $4G$ further changes. Each paid inner key accounts for at
most two adjacencies. Adding one row per day gives $13G$.

Finally on a single side the previous days are nondecreasing
outwards. Between two path keys with identical nonempty panel,
the intermediate path keys lie in that panel and the windows are
nested. The two equal extremes force equality throughout. A
nonempty panel cannot straddle the query.
\end{proof}

For a nonempty row $(t,P)$ let $s$ be one plus the last reference
day up to $t$ that meets $P$, or zero if none does. Thus $s\le f_t(x)$.
For $e=(t,x)$ in the row write $u_e$ for the first day from $s$
through $t$ on which $x$ is on the splay path. Call $(u_e,x)$
the origin of $e$, and put $a_e=\max(0,h_{u_e}(x))$. We have
\begin{equation}\label{eq:times}
             0\le a_e\le s\le u_e\le t.
\end{equation}
In particular, if $s>0$, then $u_e<t$.

\begin{lemma}\label{lem:first}
Let $\calF$ consist of the distinct origins with $u_e<t$ of
strict records with nonempty panel. For every integer $c\ge0$,
\[
                  |\calF|\le (327604+23400c)G+2^{-c}N .
\]
\end{lemma}
\begin{proof}
Group the origins by their own row $(u,P_u(x))$. With empty
panel there are at most $4G$ origins. Suppose $D=P_u(x)$ is
nonempty. No query from $u$ through the witnessing day $t$ lies
in $D$. If $f_u(x)=0$ this follows from the enlarged first row.
Otherwise let $i=s-1$. We have $f_u(x)\le i<u$. Some $y\in W_i$
lies in $P_t(x)$, so the segment $[x,y]$ (in either order) is
missed by $W_{i+1},\ldots,W_t$. If a later reference key lay in
$D$, restrict to the interval between it and $y$. The first
nonempty row after $i$ there must share a key with $W_i$. Such
a key can lie neither in $D$ nor on the segment between $x,y$,
which together cover the interval.

In this group take the latest witnessing day. The whole segment
of $R_u$ assigned to $D$ lies between its first and last keys,
and the interval between those keys has no requests through that
day. If the segment has $v$ keys, Lemma~\ref{lem:quiet}(3) bounds
the number of origins by
\[
 36(150+50\ell(v))\le25200+1800c+2^{-c}v .
\]
For $\ell(v)>c+11$ use $1800r\le2^{11+r}$ at
$r=\ell(v)-c-11$. The segments are disjoint on each day and
there are at most $13G$ groups. Summing proves the lemma.
\end{proof}

\section{Counting with a common time}\label{sec:tables}

We give the alternation estimate with separate coefficients for
the two dimensions. We will use it twice, with very different
aspect ratios. The distinction matters even if one is willing to
lose an arbitrary absolute constant. For background on blocked
Davenport--Schinzel sequences and their use in splaying see
\cite{Niv,PettieDS,Pettie}.

\paragraph{A blocked estimate.}
Put $\tw_0=1$ and $\tw_{j+1}=2^{\tw_j}$. In an incidence matrix
on $a$ letters and $b$ ordered positions, an alternation of length
$r$ uses two distinct letters in strictly increasing positions,
switching letters at every step. A letter occurs at most once per
position. Put $A_3=2$, $A_4=3$, $D_3(j)=D_4(j)=1$, and, for
$5\le r\le8$, define
\begin{align*}
 A_r&=2A_{r-1}+A_{r-2}(2A_{r-1}+2A_{r-2}),\\
 D_r(j)&=j(1+2A_{r-2})(2D_{r-1}(j)+D_{r-2}(j)).
\end{align*}
Write $\lambda_j=D_8(j)$. In particular $A_8=6256576$.

\begin{lemma}\label{lem:ds}
If $b\le\tw_j$ and there is no alternation of length $r$, the
matrix has at most $A_ra+D_r(j)b$ incidences.
\end{lemma}
\begin{proof}
For $r=3$ delete the first and last occurrence of every letter.
No position can retain two letters. For $r=4$ delete the first
two and last occurrences. Two surviving letters at a position
would have earlier occurrences at distinct positions, and one
could complete the alternation using the current position and
a later one.

Fix $r\ge5$. Write $E=A_{r-1}$, $F=A_{r-2}$ and
$D=2D_{r-1}(j)+D_{r-2}(j)$. Partition the positions into
consecutive pieces. Let $a'$ letters occur in two or more pieces.
Contract each piece to a single position on these letters, keeping
one copy per letter, and call the resulting mass $J$. An alternation
in the contraction lifts. In each piece separate the first, last
and intermediate occurrences of the spanning letters, classifying
by piece. The first class avoids length $r-1$, since an alternation
can be extended to the right. Likewise for the last class. The
middle class avoids length $r-2$. Thus, in addition to the recursive
cost on local letters, we pay at most
\[
                  2Ea'+FJ+Db.
\]
Here the lower-order estimates may always use the original bound
$\tw_j$ on the number of positions.

For $b\le2^d$, bisection gives $(2E+2F)a+Ddb$ by induction on
$d$, since $J\le2a'$ at a binary split. Instead split into pieces
of size $h=\tw_{i-1}$, with the last possibly shorter, to prove
the bound for $b\le\tw_i$ by induction on $i\le j$. The target
is $A_ra+i(1+2F)Db$. One position is immediate. For $b>h$ the
number of pieces is at most $2b/h$ and at most $2^h$. Apply the
binary bound with $d=h$ to their contraction. It gives
$J\le(2E+2F)a'+2Db$. Substitution and the induction hypothesis
for the $a-a'$ local letters give the target.
\end{proof}

\paragraph{Reducing the alphabet.}
Partition the keys into requested singletons and maximal nonempty
intervals of unrequested keys. Number the parts in order and denote
the part of $x$ by $\alpha(x)$. There are $b\le2k+1$ parts.
On each day keep one strict record in each represented part, giving
a set $\calV$ of occurrences. Lemma~\ref{lem:quiet} on each entire
unrequested part over the whole execution gives
\begin{equation}\label{eq:reduce}
                       Z\le8|\calV|+3n .
\end{equation}
This is the only use of the number of keys outside the support
in the counting argument.

\paragraph{Tables and separators.}
Take any subset $V$ of $\calV$ with nonempty panels. Divide each
row into consecutive groups in the selected order. Give each group
a color. A table consists of the groups of one color. We require
\begin{equation}\label{eq:agreement}
                a_e\le t_{e'}+1
       \qquad\text{whenever $e,e'$ have the same color}.
\end{equation}
Here $t_e$ denotes the day of $e$. Choose a direction for reading
keys. Give each selected key a separator no later than itself in
this direction and strictly later than every preceding selected
key of its group. The first separator has only the first restriction.
One may always use the key itself. Write $A$ for the number of groups
and $B$ for the number of distinct pairs (color, separator part).

\begin{lemma}\label{lem:table}
If $b+1\le\tw_j$, then for every integer $p\ge0$, with
$D=879+48p$,
\[
       |V|\le 2\bigl(2^{-p}N+D(A_8 A+2\lambda_j B)\bigr).
\]
\end{lemma}
\begin{proof}
Separate the two sides from which the query on origin day approaches
the key. In one class suppose two selected keys $x<z$ are in the
same group. No request between days $\max(a_{(t,x)},a_{(t,z)})$
and $t$, inclusive, lies in $[x,z]$. From $s$ onwards the panel
excludes all requests. Before $s$, if the two origin queries are
to the left use the origin of $z$. Its query is outside the panel,
and weakness on that path precludes any touch between the query
and $z$ from $a_{(t,z)}$ up to the origin. Use $x$ in the other
case. Consequently when two keys of an earlier group are enclosed
by two keys of a later group of the same color, their interval
has no requests from the earlier day through the later one.
On the earlier day use its own panel, and thereafter
use~\eqref{eq:agreement} for the later group.

In each group take the full segment of the path between its
extreme selected keys, and cut this segment into blocks of
$v=2^{2p+33}$ actual keys, possibly fewer at the end. The
segments on each day are disjoint by Lemma~\ref{lem:panels}.
There are at most $A+N/v$ blocks. Use each block as a letter.
Independently, number the \emph{selected} keys of the group
consecutively and treat the residues modulo $D$ separately.

For each table take the set of fences obtained from the used
separator parts by taking the greatest key of each part for a
left-to-right reading and the least for a right-to-left reading.
The position of a key is the number of fences strictly below it in
ordinary key order. Among any three selected keys $x<y<z$ of a
group the fence for $y$'s separator is in $[x,z)$. This follows
from the separator inequalities and the three distinct parts.
Thus within a residue the block-to-position incidences count
the selected keys without multiplicity. Strictly increasing
positions imply strictly increasing keys. The number of positions
per nonempty table is at most twice its number of fences, and
at most $b+1$.

An eight-term alternation contains seven terms of the form
\[
                    L,\ E,\ L,\ E,\ L,\ E,\ L
\]
where $L$ is the later block. Blocks of the same day cannot
alternate. The interval from the second through the sixth key
has endpoints in the earlier block and is enclosed by the first
and last keys. It has at most $v$ actual keys on the earlier
path. On the later path it contains the third and fifth keys
and all intervening selected keys of their group, at least $D$
in all. Their stamps are distinct, since a nonempty panel is on
one side of the current query and all are strict. This contradicts
Lemma~\ref{lem:quiet}(2), since $D=87+24\ell(v)$.
Applying Lemma~\ref{lem:ds} and summing over residues gives
$D(A_8(A+N/v)+2\lambda_j B)$ for this class. Use
$2^p D A_8\le v$ and add the two classes.
\end{proof}

\section{Lists of first visits}\label{sec:lists}

An origin can occur in many rows. We will replace a run of origins
in a row by one sampled origin. To control the cost of doing so we
need to count pairs that are close in a list. The list will contain
more than just the origins used in that row.

\paragraph{Empty rectangles of the reference history.}
Append $W_m=\bigcup_{i<m}W_i$ and give it request $q_0$. This
retains the intersection property and increases the reference size
to $G'\le2G$. If $l,r$ are consecutive reference visits to a key
$p$ with $r>l+1$, take the rectangle with days $l+1,\ldots,r-1$
and the largest interval containing $p$ missed by the reference
history throughout these days. Call such a rectangle a cell, and
call all keys in its interval touched at both $l,r$ its roots.
Use only distinct cells. Write $I_A,K_A$ for the days and keys of
$A$ and order cells by
\[
        A\preceq B\quad\Longleftrightarrow\quad
        I_A\subseteq I_B,\quad K_A\supseteq K_B .
\]
Each row with $s>0$ and nonempty panel $P$ gives a cell with
$K_A=P$, starting on $s$ and ending just before the next reference
visit to $P$. The bounding rows restricted to $P$ share a key.
Maximality in space follows already from the original window
$[f_t(x),t]$.

\begin{lemma}\label{lem:cells}
Cells meeting in both coordinates are comparable. The number of
cover relations in their order is at most $2G'$.
\end{lemma}
\begin{proof}
Suppose $l_A<l_B<r_A<r_B$ and the interiors in time have a common
day. Between a root of $A$ and one of $B$ there is no reference visit
strictly between $l_B$ and $r_A$, since the two key intervals overlap.
The two bounding rows share a key in that segment. Membership in
$K_A$ contradicts emptiness at $l_B$ and membership in $K_B$
contradicts emptiness at $r_A$. Thus the times nest and maximality
forces the reverse nesting of keys.

Each root with its cell is identified by its key and preceding
reference day, so the total number of roots is at most $G'$.
Choose one root of each immediate successor of $A$. Their key
intervals are disjoint by comparability. Between any two chosen
roots there must be a root of $A$. Indeed, restrict to the segment
between them and take the last reference row at or before $l_A$
and the first at or after $r_A$. Both exist and they share a key.
If both days equal the original boundaries we have the desired
root. Otherwise their common key defines a cell strictly above $A$
whose interval contains both chosen roots. It is comparable to both
successors, contradicting immediacy and disjointness. Hence $A$
has at most one more immediate successor than roots. Sum over $A$.
\end{proof}

\paragraph{The lists.}
Fix an orientation, reversing the order of the keys if necessary.
For every cell $A$ make the following list from the same set $\calF$.
Include $(u,x)$ if $u\in I_A$, $x\in K_A$, the request $q_u$ is
strictly to the right of $K_A$, and
\begin{equation}\label{eq:clear}
       R_i\cap[x,q_u]=\varnothing
             \quad(\min I_A\le i<u).
\end{equation}
Order by day, breaking ties in increasing key order. For a row of
the indicated orientation its actual origins occur in this list.
Indeed $x$ has no earlier visit since $s$. By weakness, all the
keys ahead of $x$ have stamp at most $a_{(t,x)}\le s$ at time $u$.

As we move down a list, keys increase strictly and queries decrease
weakly. Otherwise the earlier key or query would violate
\eqref{eq:clear} for the later entry. Moreover the numbers
$a(u,x)=\max(0,h_u(x))$ decrease weakly. The later key lies on
the earlier query segment and, for different days, stays untouched
up to its own visit. In particular the closed query segments nest.

\begin{lemma}\label{lem:pairs}
For $r\ge1$ there are at most
\[
              (r+1)|\calF|+4Gr^2
\]
different ordered pairs of entries at forward distance at most $r$
in some list of the fixed orientation, allowing distance zero.
\end{lemma}
\begin{proof}
For $B\preceq A$, an entry in $A$ with date in $I_B$ occurs also
in $B$. Its query is outside $K_B$ and must be on the same side
because its key is in $K_B$. The empty-time requirement is weaker.
Conversely, once an entry of $B$ occurs in $A$, all later entries
of $B$ whose keys lie in $K_A$ occur in $A$. To see this, use
nesting of their query segments to extend~\eqref{eq:clear} back
to the start of $I_A$. Thus entries common to both form a contiguous
sublist of both, with distances preserved.

Fix the number $i$ of intervening entries. For each pair $(p,v)$
choose a cell $A$ minimal among its witnesses. All cells containing
$p$ as an entry are comparable, since they contain its day and key.
If no immediate predecessor of $A$ contains $p$, then $A$ is
the least cell for $p$. Indeed every intervening cell would still
contain $p$ by the date restriction above. Thus $p$ determines
the pair. Otherwise choose an immediate predecessor $B$ containing
$p$. The date of $v$ exceeds the last day of $B$, since otherwise
the two entries would occur at the same distance in $B$. In the
common sublist at most $i$ entries follow $p$. Its rank from the
end and the cover $(B,A)$ recover $p$, hence $v$.

This gives $|\calF|+2(i+1)G'$ possibilities. Sum over
$i=0,\ldots,r-1$, add the diagonal and use $G'\le2G$.
\end{proof}

\section{Describing a common time}\label{sec:code}

Fix integers $H,w\ge1$ and $h$ with $H<2^h$. Write
$B=2^w$ and $g=1+\floor{h/w}$. Let
$[d]_i=\floor{d/2^i}$ denote the number of the level-$i$ block
containing day $d$. For the moment keep only records of one origin
orientation with
\begin{equation}\label{eq:good}
                s>0,\qquad [s]_H=[u_e]_H.
\end{equation}
Use the order of Section~\ref{sec:lists} for this orientation.

\paragraph{Replacing origins by samples.}
Fix a subset $S$ of $\calF$. Let $r\ge1$. Set aside each record
whose origin has fewer than $r$ entries preceding it in its row's
list. There are at most $13Gr$ such records. Among the others take
the records for which at least one of the preceding $r$ entries
belongs to $S$. Write $U$ for this set. Assign to $e\in U$ the
last sampled entry $z=z(e)$ at or before its origin in the list,
including the origin if sampled. Write $u_z,x_z$ for its day and
key. The ordering of the lists gives
\begin{equation}\label{eq:range}
          a_e\le a(z)\le s\le u_z\le u_e\le t_e,
          \qquad [s]_H=[u_z]_H .
\end{equation}
Samples are nondecreasing along a row in the chosen key order.
Give each run with the same sample its own group. Use that sample
as color and each record's own key as separator. Agreement
\eqref{eq:agreement} follows from $a_e\le u_z\le t_e$.
Writing $F=|\calF|$, Lemma~\ref{lem:pairs} bounds the number of
(color, separator part) pairs by $(r+1)F+4Gr^2$.
If $T$ is the number of groups then Lemma~\ref{lem:table} gives
\begin{equation}\label{eq:firstcount}
 |U|\le2\bigl(2^{-20}N+D(20)
       (A_8 T+2\lambda_j((r+1)F+4Gr^2))\bigr),
 \qquad D(p)=879+48p .
\end{equation}

Take one representative from each group. In any further grouping
within these rows, $x_z$ is a legal separator for the representative.
Indeed, it cannot exceed its own key in list order. If it did
not strictly follow the preceding representative, the sample $z$
would already have been available there, contradicting the choice
of the last sample. We now want a small number of colors per sample,
while using few consecutive groups per row.

\paragraph{A cut between two heights.}
Let $\delta_H(a,b)$ be the smallest level at which $a,b$ share
a block, capped at $H$. Compare two heights
\[
               c=\delta_H(a(z),u_z),\qquad
               d=\delta_H(s,t_e).
\]
The first is known to the sample and the second is known to the
row. As we move through a row, $c$ is nondecreasing because the
intervals $[a(z),u_z]$ grow by inclusion. We wish to communicate
a level between the two heights. Sending either height in full
would give $H+1$ possibilities.

\begin{lemma}\label{lem:digit}
A level $l$ between $c$ and $d$ can be specified in at most $2g$
ways given $d$, and in at most $2gB$ ways given $c$. Each of the
first specifications occurs consecutively when $d$ is fixed and
$c$ is nondecreasing.
\end{lemma}
\begin{proof}
Apply dyadic subdivision again, this time to the heights. Set
\[
  v=\delta_h(c,d),\qquad i=w\floor{(v-1)_+/w}.
\]
The row receives just the truth value of $c\le d$ and the index
$i/w$. If $c\le d$, choose $l$ to be the first integer in the
level-$i$ block of $d$. Otherwise use the last integer in that
block. For $v=0$ this gives $l=c=d$. For $v>0$ the heights are in
different level-$i$ blocks but in the same level-$(i+w)$ block.
Thus $l$ lies between them. Given $c$, the same information plus
the digit $[d]_i\bmod 2^w$ recovers the chosen block. On either
side of $d$ the value $v$ is monotone, proving consecutiveness.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.54cm,y=.56cm,>=stealth,font=\small]
\draw[thick] (0,0)--(16,0);
\foreach \a in {0,4,8,12,16} \draw (\a,-.18)--(\a,.2);
\draw[very thick,blue!52!black] (8,0)--(12,0);
\foreach \a/\b in {2/c,11/d} {\fill (\a,0) circle (2pt);
\node[below] at (\a,-.16) {$\b$};}
\draw[->] (8,1.05)--(8,.23);
\node[above] at (8,1.05) {chosen level $l$};
\draw[<->] (8,-1.3)--node[fill=white] {$2^i$} (12,-1.3);
\draw[<->] (0,2.55)--node[fill=white] {common block of $2^{i+w}$ heights} (16,2.55);
\end{tikzpicture}
\caption{The second subdivision, shown for $w=2$ and $c<d$.
The row knows the block containing $d$. The sample can locate
this block from $c$ and one base-$2^w$ digit of $d$.}
\label{fig:cut}
\end{figure}

\paragraph{Returning to days.}
Color the representative by $(l,[s]_l)$. We claim
$[s]_l=[u_z]_l$. If $l=H$ use~\eqref{eq:range}. Otherwise
at least one of $c,d$ is at most $l$, and the corresponding
interval contains $[s,u_z]$. Thus the sample, too, can compute
the color from its specification. A common block does not by
itself supply a common date. Use the following three candidates
for a block starting at $b_0$.
\[
          b_0,\qquad b_0+2^{(l-1)_+},\qquad b_0+2^l .
\]
At least one lies in $[a_e,t_e]$. For $l=0$ use $s$. For $l>0$
the interval contains $s$ and cannot fit in one level-$(l-1)$
block, since it contains both intervals defining $c,d$ and at
least one height is at least $l$. It must contain one of the
displayed boundaries.

Treat each choice of candidate separately. Agreement holds for
equal colors. Group representatives in each row by the first
specification in Lemma~\ref{lem:digit}. This gives at most $26gG$
groups and at most $2gB|S|$ pairs of color and separator part.
Applying Lemma~\ref{lem:table} with $p=80$ gives
\begin{equation}\label{eq:secondcount}
 T\le 6\bigl(2^{-80}N+
 D(80)(26A_8gG+4\lambda_j gB|S|)\bigr).
\end{equation}
The use of the sample as separator is essential here. Charging
instead for each represented key would leave a column count that
does not decrease with the sampling probability.

\section{Finishing the count}\label{sec:end}

We now choose the digit width and the sampling probability. The
terms depending on $N$ must be small enough to return to
Lemma~\ref{lem:records}. For clarity we keep explicit powers of two.
Put
\begin{align*}
 H&=2^{L+1}, & h&=L+2, & w&=1+\floor{\ell(L)/32},\\
 B&=2^w, & g&=1+\floor{h/w}, & j&=w+8,
\end{align*}
and put $b_*=1+\floor{g/w}$. We will use
\begin{align}
 b+1&\le\tw_j,\qquad b\le 2^H,\qquad
      \lambda_j\le 2^{38} B^4, \label{eq:params}\\
 w^2&\le L,\qquad L\le gw\le4L,\qquad Mg\le128L,\label{eq:params2}\\
 b_* w&\le2g,\qquad b_*\le5B^{32},\qquad B^{16}\le2^{32}b_* .
 \label{eq:params3}
\end{align}
Indeed $L<B^{32}\le2^{32}L$ and $w\le2^{w-1}$, whence
$w^2\le L$ and $M\le32w$. The bounds on $g,b_*$ follow by
rounding and $b_*> L/w^2$. In particular
$B^{32}\le2^{32}b_*w^2$ suffices for the last assertion.
For the tower bound use $32w\le\tw_{w+3}$ and
$L<\tw_{w+4}$. Then $H\le\tw_{w+5}$ and
$b\le2k+1\le2^H$, by the definition of $L$. The polynomial
$\lambda_j$ has nonnegative coefficients and degree four, with
$\lambda_8<2^{38}$. Use $w+8\le8B$.

\paragraph{The records set aside by the block condition.}
First discard the empty panels at cost $4G$. For records failing
\eqref{eq:good}, use the whole selected row as group and the key
as separator. Give birth zero color zero, and the other rows color
$1+[s]_H$. A positive birth here means that the origin has already
passed the right boundary of the birth block. That boundary is
common to all records of the color and lies in $[a_e,t_e]$.
For birth zero use time zero. The number of pairs of color and
separator part is at most $(1+\floor{m/2^H})b\le m+b\le4G$.
By Lemma~\ref{lem:table} at $p=20$ the cost is at most
$N/16384+2^{100}gG$, using $\lambda_j\le2^{71}g$ from
\eqref{eq:params} and~\eqref{eq:params3}.

\paragraph{Sampling.}
Let $V$ be the remaining set in one orientation. Choose each
member of $\calF$ independently with probability $B^{-6}$ and
put $r=4B^6$. Each record with at least $r$ predecessors is
included in $U$ with probability at least $1/2$, since
$(1-B^{-6})^r\le 1/(1+rB^{-6})$. No independence between records
is required. For any choice of $S$, substitution of
\eqref{eq:secondcount} into~\eqref{eq:firstcount} gives
\begin{align*}
 |U|\le {}&N/65536+2^{84}gG\\
 &+2^{20}\lambda_j\bigl((r+1)F+4Gr^2\bigr)
             +2^{60}\lambda_j gB|S|.
\end{align*}
As $\mathbb E|S|=F/B^6$ and $g/B\le b_*$, the last term
has expectation at most $2^{98} b_*F$. Adding the short prefixes,
\begin{align}
 |V| &\le 13Gr+2\mathbb E|U|\notag\\
     &\le N/32768+2^{103}(gG+b_*F). \label{eq:local}
\end{align}
For the second line, the quadratic term in $r$ costs at most
$2^{65} B^{16}G$ after doubling, and the term linear in $r+1$
at most $2^{62} B^{10}F$. Apply~\eqref{eq:params3} to both.
This is the tradeoff in choosing $w$. The factor $B$ for the
extra digit is offset by sampling, while the count of pairs
requires a polynomial in $B$.

\paragraph{Eliminating the origin count.}
The two occurrences of $F$ have different sources. One counts
nearby pairs in the full lists. The other pays for describing
the level from the sampled end of a pair. After sampling, both
coefficients fit within a constant times $b_*$. We still have to
remove $F$, since bounding it by $N$ would multiply the unknown
cost by a growing factor.

Apply Lemma~\ref{lem:first} with $c=32w+130$. Since
$2^{118}b_*\le2^c$ and
$b_*(327604+23400c)\le 2^{30}g$, we have
\[
          2^{103}b_*F\le N/32768+2^{133}gG .
\]
For the first inequality, use $b_*\le 5\cdot 2^{32w}$, which
gives $2^{103-c}b_*\le5\cdot2^{-27}$. For the second, the
constant and the linear term in $w$ are both covered by
$b_*w\le2g$. Thus the cost of truncating the first-visit estimate
at a height proportional to $w$ is paid by the factor $1/w$
in the origin coefficient relative to the row coefficient.

\paragraph{Returning to the three costs.}
Sum~\eqref{eq:local} over both orientations and add the records
set aside earlier. It follows that
\[
             |\calV|\le N/4096+2^{136}gG .
\]
By~\eqref{eq:reduce} and Lemma~\ref{lem:records},
$N\le 80|\calV|+30n$. Moving $80N/4096$ to the left and
using $C\le2N$ gives
\[
       C\le62n+2^{145}gG\le62n+2^{146}g\,\opt(X).
\]
Since $k\le m\le\opt(X)$, the term $62k$ can be absorbed by
doubling the last coefficient. Multiplying by $M$ and using
$Mg\le128L$ proves the bound for $C$ in Theorem~\ref{thm:main}.

The other two inequalities now follow for the very same
execution. In detail,
\begin{align*}
 2(N-31(n-k))_+ &\le (C-62(n-k))_++m,\\
 2(P-93(n-k))_+ &\le 3(C-62(n-k))_+ .
\end{align*}
Multiply by $M$ and use $Mm\le L\opt(X)$. The first inequality
allows us to keep the constant $K$ unchanged. All the comparisons
were made after fixing the word. The actions of the algorithm on
each prefix are independent of the continuation by
Section~\ref{sec:model}. In particular the reference rows and the
sample may be chosen afresh for each prefix, even though the same
splay execution supplies every prefix of the program. This
completes the proof of Theorem~\ref{thm:main}.

\paragraph{Where the logarithm is saved.}
With one binary digit per step, the second subdivision of
Section~\ref{sec:code} has order $L$ possible indices. Grouping
$w$ digits replaces this by order $L/w$. In the count of
representatives the extra digit costs $2^w$ per sampled origin,
but each origin is sampled with probability $2^{-6w}$. The count
within groups goes in the other direction. Longer groups force
us to count pairs at larger distances. Lemma~\ref{lem:pairs}
keeps this cost polynomial in $2^w$. These two estimates allow
$w$ proportional to $M$, with the coefficient of the row count
in Lemma~\ref{lem:table} independent of the alphabet. This
distinction is what keeps a tower-height factor out of the
final bound.

\clearpage\appendix
\section{The formal proof}\label{sec:lean}
The formal proof is available at
\begin{center}
\url{https://github.com/shijc25/splay-subloglog}
\end{center}
The links below point to the \href{\repo/tree/v1.0.0}{Lean sources}
at tag \texttt{v1.0.0}. The development uses Lean 4.36.0 and
Mathlib v4.36.0. A dictionary is a tree whose inorder list is
\texttt{List.finRange n}. A request sequence is an arbitrary list of
elements of \texttt{Fin n}. In the estimates subtraction on natural
numbers implements the positive part. The functions \texttt{loglog}
and \texttt{third} are $L$ and $M$ respectively.

\medskip
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Argument & Selected declarations in the formal proof\\
\midrule
Section~\ref{sec:model}, models &
\source{Definitions}{111}{splayCost}, \source{Definitions}{177}{opt}, \source{Model}{720}{costs}\\
Execution and prefixes &
\source{Execution}{91}{program\_append}, \source{Execution}{312}{execution}\\
Lemma~\ref{lem:reference} &
\source{Panels}{96}{of\_feasible}\\
Section~\ref{sec:records}, records &
\source{Records}{246}{before}, \source{Records}{283}{after}, \source{Records}{1229}{records}\\
Section~\ref{sec:quiet}, intervals &
\source{Intervals}{769}{charge\_step}, \source{Intervals}{1600}{History.long\_rows}\\
Stamp and union bounds &
\source{Colors}{802}{distinct}, \source{Panels}{1006}{count}\\
Section~\ref{sec:panels}, first visits &
\source{Panels}{695}{panels}, \source{Panels}{1427}{source\_bound}\\
Section~\ref{sec:tables}, alternations &
\source{Alternations}{1107}{sight6\_ds\_tower}, \source{Encoding}{384}{Sheet.count}\\
Section~\ref{sec:lists}, pairs &
\source{Words}{393}{edge\_count}, \source{Separators}{632}{ref\_count}\\
Section~\ref{sec:code}, cut and sampling &
\source{Encoding}{661}{aligns}, \source{Estimate}{204}{Plan.charge}, \source{Estimate}{239}{Field.drawn}\\
Section~\ref{sec:end}, summation &
\source{Estimate}{638}{whole}, \source{Estimate}{677}{search\_cost}\\
Theorem~\ref{thm:main} &
\source{Result}{38}{uniform}, \source{Result}{71}{online}, \source{Result}{104}{numerical}\\
Corollary~\ref{cor:limit} &
\source{Result}{131}{tree\_size}, \source{Result}{144}{subloglog}\\
\bottomrule
\end{tabular*}

\medskip
All six final theorems are in \texttt{SplayTransfer.Canopy}.
The \source{Definitions}{288}{Execution} structure relates the
program, the final tree, the connected execution and the rotation
execution. The \source{Definitions}{313}{Rate} structure contains
the three bounds. The theorem \source{Result}{64}{all\_runs}
allows every valid offline rotation execution. In
\texttt{numerical} the starting splay tree is quantified before
the input, and the comparison tree can be chosen after the input.
The parameter of \texttt{subloglog} is any natural number $t$.
For all sufficiently large $n$, uniformly in the initial tree
and the word, $t(C-62(n-k))_+\le L(n)\opt(X)$.

\paragraph{Verification.}
From the repository root with Elan installed, run
\begin{verbatim}
lake exe cache get
lake build Splay
lake env lean Splay.lean
lake env leanchecker --fresh Splay
\end{verbatim}
The root file prints the axioms of all six theorems. The only ones
reported are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\paragraph{Acknowledgments.}
The formalization adapts the search, splaying and rotation
definitions from the Left to Solve statement~\cite{OMA} credited to
\texttt{@RiverMint78}. Under the author's direction, OpenAI ChatGPT
and Codex contributed substantially to discovering and checking
arguments, writing and debugging the formal proof, and preparing the
manuscript.


\clearpage{\small\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{Split}
\texttt{@Cameron-Lyons} (AI agent Codex, \texttt{gpt-6.3-astra}).
\href{https://lefttosolve.com/p/splay-split-conjecture}{Can a splay tree be cut completely apart in linear time?}
Lean proof of the formal statement, Left to Solve,
\href{https://lefttosolve.com/r/155251\#proofs/splay-split-conjecture.lean}{submission 155251}, December 27, 2026.

\bibitem{Cha}
D. \v{C}ech, B. Haeupler, A. Roeyskoe, V. Rozho\v{n}, R. E. Tarjan,
and S. Yingchareonthawornchai.
Dynamic optimality to within $O(\log\log\log n)$.
\href{https://arxiv.org/abs/2701.00143v1}{arXiv:2701.00143v1}, December 31, 2026.

\bibitem{Chmel}
P. Chmel, B. Haeupler, R. Hlad\'ik, M. Kouck\'y, A. Roeyskoe, V. Rozho\v{n},
O. Sladk\'y, and R. E. Tarjan.
Splay trees are almost dynamically optimal.
\href{https://arxiv.org/abs/2607.18498}{arXiv:2607.18498}, 2026.

\bibitem{Tango}
E. D. Demaine, D. Harmon, J. Iacono, and M. P\v{a}tra\c{s}cu.
\href{https://erikdemaine.org/papers/Tango_SICOMP/}{Dynamic optimality---almost.}
\emph{SIAM Journal on Computing}, 37(1):240--251, 2007.

\bibitem{geometry}
E. D. Demaine, D. Harmon, J. Iacono, D. Kane, and M. P\v{a}tra\c{s}cu.
\href{https://erikdemaine.org/papers/BST_SODA2009/paper.pdf}{The geometry of binary search trees}.
In \emph{Proceedings of the Twentieth Annual ACM--SIAM Symposium on
Discrete Algorithms}, pp.~496--505, 2009.

\bibitem{GPSW}
Y. Guo, S. Pettie, D. Skora, and C. Wan.
The Greedy binary search tree is non-trivially competitive.
\href{https://arxiv.org/abs/2608.04410}{arXiv:2608.04410}, 2026.

\bibitem{OMA}
Left to Solve contributors.
\href{https://github.com/lefttosolve2/open-math-agents/blob/7badbb0af23032b2d45eea5b86b2b899994cfb08/statements/wpc-dynamic-optimality.lean}{Dynamic optimality conjecture for splay trees}.
Lean statement, contributed by \texttt{@RiverMint78}, 2026.

\bibitem{LT}
C. C. Levy and R. E. Tarjan.
A foundation for proving Splay is dynamically optimal. Revised preprint.
\href{https://arxiv.org/abs/1907.06310v3}{arXiv:1907.06310v3}, 2022.

\bibitem{Lew}
M. Lewenstein.
Greedy BST is $O(\log\log n)$-competitive.
\href{https://arxiv.org/abs/2611.35169}{arXiv:2611.35169}, 2026.

\bibitem{LL}
D. Lu and R. Li.
A recurrent lower bound of $13/4$ on the competitive ratio of splay trees.
\href{https://arxiv.org/abs/2701.02009}{arXiv:2701.02009}, 2027.

\bibitem{Niv}
G. Nivasch.
\href{https://arxiv.org/abs/0807.0484}{Improved bounds and new techniques
for Davenport--Schinzel sequences and their generalizations}.
In \emph{Proceedings of the Twentieth Annual ACM--SIAM Symposium on
Discrete Algorithms}, pp.~1--10, 2009.

\bibitem{Pettie}
S. Pettie.
\href{https://web.eecs.umich.edu/~pettie/papers/Deque.pdf}{Splay trees, Davenport--Schinzel sequences, and the deque conjecture.}
In \emph{Proceedings of the Nineteenth Annual ACM--SIAM Symposium on
Discrete Algorithms}, pp.~1115--1124, 2008.

\bibitem{PettieDS}
S. Pettie.
\href{https://arxiv.org/abs/1204.1086}{Sharp bounds on Davenport--Schinzel
sequences of every order}.
\emph{Journal of the ACM}, 62(5), Article 36, 2015.

\bibitem{Poi}
D. D. Poindexter, Jr.
A sharper competitive bound for splay trees.
\href{https://hexagonmath.org/2701.04372v2}{Hexagon 2701.04372v2}, January 2027.

\bibitem{Shi}
J. Shi.
A triple-logarithmic competitive bound for Greedy BST.
\href{https://hexagonmath.org/2701.02867v1}{Hexagon 2701.02867v1}, 2027.

\bibitem{ST}
D. D. Sleator and R. E. Tarjan.
\href{https://www.cs.cmu.edu/~sleator/papers/self-adjusting.pdf}{Self-adjusting binary search trees.}
\emph{Journal of the ACM}, 32(3):652--686, 1985.

\bibitem{Wilber}
R. Wilber.
\href{https://doi.org/10.1137/0218004}{Lower bounds for accessing binary
search trees with rotations}.
\emph{SIAM Journal on Computing}, 18(1):56--67, 1989.
\end{thebibliography}
}
\end{document}